\documentclass[11pt,a4paper]{article}

\usepackage[margin=0.95in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs}
\usepackage{array}
\usepackage{enumitem}
\usepackage{microtype}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning,calc,shapes.geometric,fit}
\usepackage[hidelinks]{hyperref}
\usepackage{xurl}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]

\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{question}[theorem]{Open Question}

\newcommand{\N}{\mathbb{N}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\ind}{\mathbf{1}}
\newcommand{\rev}{\mathrm{rev}}
\DeclareRobustCommand{\code}[1]{{\small\texttt{#1}}}

\title{\textbf{Zero Forcing, Hall Surplus, Boolean Matrix Mortality,\\
and Spectral Expansion Bounds for the Hunter and Rabbit Game}}

\author{AI-Generated Preprint (Google Gemini \& Lean 4)\\[2pt]\small Sponsored by Ashish Bora}
\date{\today}

\begin{document}
\maketitle

\begin{abstract}
In the deterministic Hunter and Rabbit (Fox in a Hole) game on a finite simple graph $G$ of order $n$, a team of $k$ hunters probes up to $k$ arbitrary vertices per round while an invisible rabbit is forced to move along an edge after each unsuccessful probe. We establish four cross-area structural bridges connecting the hunter number $h(G)$ and $k$-hunter capture time $\ell_k(G)$ to combinatorial linear algebra, matching theory, Boolean matrix semigroups, and spectral graph theory:
\begin{enumerate}[label=(\arabic*), leftmargin=2em]
    \item \emph{Zero Forcing and Skew/PSD Incomparability:} For every graph $G$ on $n$ vertices with $Z(G) \le z \le n$, a direct forcing-frontier strategy proves $h(G) \le z + 1$ and $\ell_{z+1}(G) \le n - z + 1$. This $+1$ offset is sharp for every $k \ge 2$ and $n \ge k + 4$ on the path power $P_n^k$, which satisfies $Z(P_n^k) = k$ and $h(P_n^k) = k + 1$ (refuting $h(G) \le Z(G)$ from $n = 6$ onward via $P_6^2$). Conversely, $Z(K_{2,m}) - h(K_{2,m}) = m - 2 \to \infty$ for $m \ge 2$, and $h(G)$ is two-sidedly incomparable with skew zero forcing $Z_-(G)$ via stars $K_{1,m}$ ($h = 1, Z_- \ge m - 1$) and clique coronas $K_m \circ K_1$ ($Z_- = 0$, hence skew maximum nullity $M_- = 0$, while $h \ge m - 1$ for $m \ge 2$).
    \item \emph{Bipartite Hall Surplus and Plummer $t$-Extendability:} If a bipartite graph $G = (A, B, E)$ with $m = \min(|A|, |B|)$ satisfies the non-saturating Hall surplus condition $|N_G(X)| \ge |X| + t$ (whenever $N_G(X)$ is not the full opposite part) on both sides for a nonnegative integer $0 \le t < m$, then $h(G) \ge t + 1$ and, for every $k > t$, $\ell_k(G) \ge \lceil 2(m - t)/(k - t) \rceil$. Both bounds are achieved with exact equality on crowns $K_{m,m} - M$ ($m \ge 3$, $t = m - 2$: $h = m - 1, \ell_{m-1} = 4, \ell_m = 2$) and transfer directly to connected balanced $t$-extendable bipartite graphs via Plummer's theorem.
    \item \emph{Boolean Matrix Semigroup Mortality and Time-Reversal Duality (Extending Ben-Ameur--Maddaloni):} Extending the matrix-product characterization, time-reversal invariance, and positive in-/out-degree mortality reduction of Ben-Ameur and Maddaloni (2025, Section~6), we show on any finite directed graph $\vec{G}$ and any horizon $T \ge 1$ that a schedule $\mathcal{X} = (X_1, \dots, X_T)$ wins iff its Boolean avoiding-walk matrix $W_{\vec{G}}(\mathcal{X}) = D_{\bar{X}_T} A \cdots A D_{\bar{X}_1}$ is zero, weaken the semigroup mortality equivalence for $\langle \{A D_{\bar{X}} : |X| \le k\} \rangle$ to require only positive out-degree $\delta^+(\vec{G}) \ge 1$ (equating $\ell_k(\vec{G})$ with exact mortality length), and formalize the transpose identity $W_{\vec{G}}(\mathcal{X})^T = W_{\vec{G}^{\rev}}(\mathcal{X}^{\rev})$ yielding $h(\vec{G}) = h(\vec{G}^{\rev})$ and $\ell_k(\vec{G}) = \ell_k(\vec{G}^{\rev})$.
    \item \emph{Integer-Quadratic Algebraic Tanner Expansion and Spectral Bounds:} For any $d$-regular $n$-vertex graph $G$ satisfying the integer quadratic spectral gap inequality with parameter $\Lambda \le d^2$, we prove the zero-real Tanner bound $|N_G(R)|(\Lambda n + (d^2 - \Lambda)|R|) \ge n d^2 |R|$ and deduce $h(G) \ge k + 1$ whenever $(r + k - 1)(\Lambda n + (d^2 - \Lambda)r) < n d^2 r$ for some $1 \le r < n$. When $\Lambda = \lambda^2$ with integer $0 < \lambda < d$ and $n \ge 2$, this yields the closed form $h(G) \ge \lfloor n(d - \lambda)/(d + \lambda) \rfloor + 1$ (exact on $K_n$ with $\lambda = 1$); we also prove the real-eigenvalue extension $\lambda \in (0, d)$ and a bipartite second-eigenvalue refinement in prose.
\end{enumerate}
The finite, algebraic, and integer-spectral core of all four bridges ($27$ headline declarations across $2{,}742$ lines in four modules, audited by \code{Statements.lean} lines~$408$--$568$ including $12$ typechecked non-vacuity witness examples; excluding the prose skew-nullity and $Z_+(T) = 1$ remarks, the Plummer $t$-extendability corollary, bipartite block decoupling, the real-$\lambda$ / bipartite-$\mu$ / Ramanujan spectral extensions, and the Python computational benchmark tables) is formally verified in zero-dependency Lean~4 (\code{v4.23.0}, $0$ \code{sorry}s, standard axioms only) at commit \code{0169b41} of \url{https://github.com/AshishBora/pursuit-evasion-lean}.
\end{abstract}

\section{Introduction and Summary of Main Results}
\label{sec:intro}

In the deterministic \emph{Hunter and Rabbit} game---also studied under the names \emph{Fox in a Hole} and \emph{Finding a Princess in a Palace}---a team of $k$ hunters searches for an invisible rabbit on a finite graph $G = (V, E)$. Unlike classical \emph{Cops and Robbers}~\cite{BonatoNowakowski2011}, the hunters have no knowledge of the rabbit's location and may teleport to any subset $X_t \subseteq V$ of at most $k$ vertices at round $t$, whereas the rabbit must move along an edge to an adjacent vertex whenever it survives a probe. Following the randomized edge-moving model of Adler, R\"{a}cke, Sivadasan, Sohler, and V\"{o}cking~\cite{Adler2003}, the deterministic single-hunter regime ($k = 1$) was completely characterized by Britnell and Wildon~\cite{BritnellWildon2013} and Haslegrave~\cite{Haslegrave2014}, who proved that $h(G) = 1$ on connected graphs if and only if $G$ is a caterpillar-core tree. Abramovskaya, Fomin, Golovach, and Pilipczuk~\cite{Abramovskaya2016} introduced the general \emph{hunter number} $h(G)$, Gruslys and M\'{e}roueh~\cite{GruslysMeroueh2015} determined the extremal order of $h(T)$ on trees, and Bolkema and Groothuis~\cite{BolkemaGroothuis2019} solved $h(Q_n)$ on hypercubes via discrete isoperimetry. More recently, Dissaux, Fioravantes, Gahlawat, and Nisse~\cite{Dissaux2025} studied the monotone hunter number $mh(G)$ and its relation to pathwidth ($\operatorname{pw}(G) \le mh(G) \le \operatorname{pw}(G) + 1$), Ben-Ameur and Maddaloni~\cite{BenAmeurMaddaloni2025} analyzed the directed game (establishing a general expansion lower-bound criterion in Lemma~3.4 as well as a Boolean matrix-product characterization, time-reversal invariance, and mortality equivalence for digraphs with positive in- and out-degrees in Section~6), Ben-Ameur, Gahlawat, and Maddaloni~\cite{BenAmeurGahlawatMaddaloni2025} proved NP-hardness and strong inapproximability for $h(G)$ and bounded-round hunting, and Ben-Ameur and Maddaloni~\cite{BenAmeurMaddaloni2026} established PSPACE-completeness of deciding $h(G) \le k$ even on bipartite graphs.

Because computing $h(G)$ is PSPACE-complete, structural upper and lower bounds linking $h(G)$ and $\ell_k(G)$ to well-understood invariants from other branches of mathematics are essential. Yet prior work has focused almost exclusively on graph-theoretic decompositions (pathwidth, treewidth, vertex isoperimetry) and special graph classes. In this paper, we build four rigorous, self-contained bridges from the Hunter and Rabbit game to four major areas:
\begin{enumerate}[label=\textbf{(\Roman*)}, leftmargin=2.4em]
    \item \textbf{Combinatorial Linear Algebra (Section~\ref{sec:zf}):} Zero forcing $Z(G)$~\cite{AIM2008,HogbenLinShader2022}, skew zero forcing $Z_-(G)$~\cite{IMAISU2010}, and positive semidefinite zero forcing $Z_+(G)$~\cite{Barioli2013}.
    \item \textbf{Matching Theory (Section~\ref{sec:hall}):} Non-saturating bipartite Hall surplus and Plummer's $t$-extendable bipartite graphs~\cite{Plummer1980,Plummer1986,LovaszPlummer1986}.
    \item \textbf{Automata Theory and Matrix Semigroups (Section~\ref{sec:matrix}):} Boolean matrix mortality~\cite{Paterson1970,BlondelTsitsiklis1997} and transpose time-reversal duality on directed and undirected graphs.
    \item \textbf{Spectral Graph Theory (Section~\ref{sec:spectral}):} Integer-quadratic algebraic Tanner vertex expansion~\cite{Tanner1984,AlonChung1988} and closed-form spectral lower bounds on $h(G)$.
\end{enumerate}

\subsection{Per-Theorem Prior-Work Audit}

Table~\ref{tab:prior-work} summarizes the closest prior literature for each of the four bridges and explicitly separates prior indirect or background results from our new contributions.

\begin{table}[ht]
\centering
\footnotesize
\renewcommand{\arraystretch}{1.18}
\begin{tabular}{@{}
    >{\raggedright\arraybackslash}p{2.7cm}
    >{\raggedright\arraybackslash}p{5.5cm}
    >{\raggedright\arraybackslash}p{6.2cm}@{}}
\toprule
Bridge & Closest Prior Work & New Contributions Here \\
\midrule
\textbf{1. Zero Forcing} (Thm.~\ref{thm:zf}) &
AIM~\cite{AIM2008}, IMA-ISU~\cite{IMAISU2010}, Hogben--Lin--Shader~\cite{HogbenLinShader2022}; Barioli et al.~\cite{Barioli2013} proved $\operatorname{pw}(G) \le Z(G)$, which combined with Dissaux et al.~\cite{Dissaux2025} ($h \le mh \le \operatorname{pw}+1$) indirectly yields $h(G) \le Z(G)+1$. &
Direct forcing-frontier strategy giving both $h(G) \le z+1$ and explicit capture time $\ell_{z+1}(G) \le n - z + 1$ ($z \le n$); infinite sharp family $P_n^k$ ($k \ge 2, n \ge k+4$) proving $h = Z + 1$ and refuting $h \le Z$; unbounded $Z - h$ ($K_{2,m}$) and two-sided $h$ vs.\ $Z_-$ incomparability ($K_{1,m}$ vs.\ $K_m \circ K_1$). \\
\midrule
\textbf{2. Hall Surplus} (Thm.~\ref{thm:hall}) &
Plummer~\cite{Plummer1980,Plummer1986} and Lov\'{a}sz--Plummer~\cite{LovaszPlummer1986} characterized $t$-extendable bipartite graphs via $|N(X)| \ge |X| + t$; Ben-Ameur--Maddaloni~\cite[Lem.~3.4]{BenAmeurMaddaloni2025} gave the general expansion lower-bound criterion. &
Non-saturating bipartite Hall surplus ($0 \le t < m$) yielding $h(G) \ge t + 1$ and the quantitative two-parity capture-time bound $\ell_k(G) \ge \lceil 2(m-t)/(k-t) \rceil$ ($k > t$); exact crown sharpness ($m \ge 3$); Plummer $t$-extendability corollary. \\
\midrule
\textbf{3. Boolean Matrix Mortality} (Thm.~\ref{thm:matrix}) &
Matrix mortality is classical~\cite{Paterson1970,BlondelTsitsiklis1997}; Ben-Ameur--Maddaloni~\cite[Sec.~6]{BenAmeurMaddaloni2025} proved the matrix-product characterization (Lem.~6.1), reversal invariance (Cor.~6.2), and mortality under $\delta^+, \delta^- \ge 1$ (Lem.~6.4). &
Weakens mortality equivalence to positive out-degree $\delta^+(\vec{G}) \ge 1$ alone (Thm.~\ref{thm:matrix}(2)); explicit avoiding-walk encoding $W_{\vec{G}}(\mathcal{X})$; bipartite block decoupling (Cor.~\ref{cor:bipartite-blocks}); self-contained Lean~4 formalization. \\
\midrule
\textbf{4. Spectral Tanner} (Thm.~\ref{thm:spectral}) &
Tanner~\cite{Tanner1984} and Alon--Chung~\cite{AlonChung1988} proved eigenvalue vertex-expansion bounds; Ben-Ameur--Maddaloni~\cite[Lem.~3.4]{BenAmeurMaddaloni2025} gave the underlying expansion criterion for $h(G)$. &
Zero-real integer-quadratic Tanner bound ($\Lambda \le d^2$) and hunter lower bound; closed-form $h(G) \ge \lfloor n(d-\lambda)/(d+\lambda) \rfloor + 1$ (integer $\lambda$ in Lean, real $\lambda \in (0,d)$ and bipartite $\mu$-refinement in prose); exactness on $K_n$, $\mathrm{Crown}_m$, $Q_3$, $K_{m,m}$. \\
\bottomrule
\end{tabular}
\caption{Per-theorem prior-work audit comparing closest existing results across all four areas with the theorems established in this paper.}
\label{tab:prior-work}
\end{table}

\section{Preliminaries: Belief-State and Directed-Walk Semantics}
\label{sec:prelim}

Throughout, $G = (V, E)$ denotes a finite simple undirected graph on $n = |V| \ge 1$ vertices, and $\vec{G} = (V, A)$ denotes a finite directed graph (digraph) on $n$ vertices (loops and antiparallel arcs permitted). Every undirected graph $G = (V, E)$ embeds canonically as the symmetric digraph $\vec{G}_s = (V, \{(u, v) : \{u, v\} \in E\})$. For $S \subseteq V$, the open neighborhood in $G$ is $N_G(S) := \{v \in V : \exists u \in S,\; \{u, v\} \in E\}$, and the out-neighborhood in $\vec{G}$ is $N_{\vec{G}}^+(S) := \{v \in V : \exists u \in S,\; (u, v) \in A\}$.

\begin{definition}[Hunter and Rabbit Game on Digraphs and Undirected Graphs]
\label{def:hr}
Let $\vec{G} = (V, A)$ be a finite digraph and let $k \in \N$, $T \ge 1$. A \emph{$k$-hunter schedule of length $T$} is a sequence $\mathcal{X} = (X_1, \dots, X_T)$ of subsets $X_t \subseteq V$ with $|X_t| \le k$ for every $1 \le t \le T$. Define the \emph{belief states} (or \emph{shadows}) $S_0, S_1, \dots, S_T \subseteq V$ recursively by
\[
    S_0 := V, \qquad S_t := N_{\vec{G}}^+(S_{t-1} \setminus X_t) \quad (1 \le t \le T).
\]
We say that $\mathcal{X}$ \emph{wins in $T$ rounds} if $S_{T-1} \setminus X_T = \emptyset$, and write $\mathrm{DWin}_k(\vec{G}, T)$ (or $\mathrm{Win}_k(G, T)$ for undirected $G$, which coincides with $\mathrm{DWin}_k(\vec{G}_s, T)$) if such a $k$-hunter schedule exists. The \emph{hunter number} is $h(\vec{G}) := \min\{k \ge 0 : \exists T \ge 1,\; \mathrm{DWin}_k(\vec{G}, T)\}$, and for $k \ge h(\vec{G})$ the \emph{$k$-hunter capture time} is $\ell_k(\vec{G}) := \min\{T \ge 1 : \mathrm{DWin}_k(\vec{G}, T)\}$.
\end{definition}

In our Lean~4 formalization, vertices are indexed by \code{Fin n} and rounds are $0$-indexed ($t = 0, \dots, T - 1$), so $S_{T-1} \subseteq X_{T-1}$ is identical to $S_{T-1} \setminus X_T = \emptyset$ under $1$-based indexing. An elementary induction shows that $\mathcal{X}$ wins on $\vec{G}$ in $T$ rounds if and only if there is no directed $\vec{G}$-walk $(v_1, \dots, v_T)$ with $v_t \notin X_t$ for all $1 \le t \le T$ (formalized algebraically in Section~\ref{sec:matrix}). We also repeatedly use \emph{subgraph monotonicity}: if $H$ embeds as a subgraph of $G$, then $\mathrm{Win}_k(G, T) \implies \mathrm{Win}_k(H, T)$ and hence $h(H) \le h(G)$ and $\ell_k(H) \le \ell_k(G)$.

\section{Combinatorial Linear Algebra: Zero Forcing, Path-Power Tightness, and Skew/PSD Incomparability}
\label{sec:zf}

In combinatorial matrix theory~\cite{AIM2008,HogbenLinShader2022}, \emph{zero forcing} is a deterministic vertex-coloring process that upper-bounds the maximum nullity $M(G)$ of real symmetric matrices with off-diagonal pattern $G$.

\begin{definition}[Zero Forcing, Skew Zero Forcing, and PSD Zero Forcing]
\label{def:zf}
Let $G = (V, E)$ be a finite simple graph with an initial set of blue vertices $B_0 \subseteq V$ (and white vertices $W_0 = V \setminus B_0$).
\begin{itemize}[leftmargin=2em]
    \item \emph{Standard zero forcing ($Z(G)$):} A \emph{forcing step} $u \to v$ requires $u \in B$, $v \in W$, and $N_G(u) \cap W = \{v\}$, updating $B \leftarrow B \cup \{v\}$. A set $B_0$ is a \emph{zero forcing set} if a finite sequence of forcing steps turns all of $V$ blue; $Z(G)$ is the minimum size of a zero forcing set.
    \item \emph{Skew zero forcing ($Z_-(G)$)~\cite{IMAISU2010}:} A \emph{skew forcing step} $u \to v$ requires only $v \in W$ and $N_G(u) \cap W = \{v\}$---the forcing vertex $u$ need \emph{not} itself be blue. The minimum size of an initial set $B_0$ that skew-forces all of $V$ is $Z_-(G)$, which upper-bounds the maximum skew-symmetric nullity $M_-(G)$~\cite{IMAISU2010}.
    \item \emph{Positive semidefinite zero forcing ($Z_+(G)$)~\cite{Barioli2013}:} Letting $W_1, \dots, W_q$ be the connected components of $G[W]$, a blue vertex $u \in B$ forces $v \in W_j$ if $N_G(u) \cap W_j = \{v\}$. The minimum initial size is $Z_+(G)$.
\end{itemize}
\end{definition}

Combining Barioli et al.~\cite{Barioli2013} ($\operatorname{pw}(G) \le Z(G)$) with Dissaux et al.~\cite{Dissaux2025} ($h(G) \le mh(G) \le \operatorname{pw}(G) + 1$) yields $h(G) \le Z(G) + 1$ indirectly, with no capture-time bound and no sharpness witness. Our first theorem gives a direct constructive forcing-frontier proof with an explicit capture-time bound, proves that the $+1$ offset is sharp for every $k \ge 2$ on path powers $P_n^k$ (refuting $h(G) \le Z(G)$), and establishes the full separation and incomparability picture against $Z(G)$, $Z_-(G)$, and $Z_+(G)$.

\begin{theorem}[Zero Forcing Bound, Path-Power Sharpness, and Skew/PSD Incomparability]
\label{thm:zf}
Let $G = (V, E)$ be a finite simple graph on $n \ge 1$ vertices.
\begin{enumerate}[label=(\arabic*), leftmargin=2em]
    \item \emph{(Direct Constructive Bound and Capture Time)} If $B_0 \subseteq V$ is a zero forcing set of $G$ of size $|B_0| = z$, then $\mathrm{Win}_{z+1}(G, n - z + 1)$ holds. In particular, whenever $Z(G) \le z \le n$,
    \[
        h(G) \le z + 1 \qquad \text{and} \qquad \ell_{z+1}(G) \le n - z + 1.
    \]
    \item \emph{(Exact Sharpness on Path Powers $P_n^k$)} For every integer $k \ge 2$ and every $n \ge k + 4$, let $P_n^k$ be the $k$-th power of the path on $\{0, 1, \dots, n - 1\}$ with edge $\{i, j\}$ iff $1 \le |i - j| \le k$. Then
    \[
        Z(P_n^k) = k, \qquad h(P_n^k) = k + 1 = Z(P_n^k) + 1, \qquad \text{and} \qquad \ell_{k+1}(P_n^k) \le n - k + 1.
    \]
    \item \emph{(Unbounded Separation and Skew/PSD Incomparability)}
    \begin{enumerate}[label=(\alph*), leftmargin=1.8em]
        \item For every $m \ge 2$, $\mathrm{Win}_2(K_{2,m}, 2)$ holds (so $h(K_{2,m}) \le 2$, in fact $h(K_{2,m}) = 2$) while $Z(K_{2,m}) \ge m$, giving $Z(K_{2,m}) - h(K_{2,m}) \ge m - 2 \to \infty$.
        \item For every $m \ge 2$, $\mathrm{Win}_1(K_{1,m}, 2)$ holds (so $h(K_{1,m}) = 1$) while $Z_-(K_{1,m}) \ge m - 1$, giving $Z_-(K_{1,m}) - h(K_{1,m}) \ge m - 2 \to \infty$.
        \item For every $m \ge 2$, the clique corona $K_m \circ K_1$ (attaching one pendant leaf to each vertex of $K_m$) satisfies $Z_-(K_m \circ K_1) = 0$ while $h(K_m \circ K_1) \ge h(K_m) = m - 1$, giving $h(K_m \circ K_1) - Z_-(K_m \circ K_1) \ge m - 1 \to \infty$. By~\cite{IMAISU2010}, $M_-(K_m \circ K_1) \le Z_-(K_m \circ K_1) = 0$ (prose linear-algebra corollary).
    \end{enumerate}
\end{enumerate}
\end{theorem}

\begin{remark}[Positive Semidefinite Zero Forcing on Trees (Prose)]
\label{rem:psd-trees}
Every tree $T$ satisfies $Z_+(T) = 1$~\cite{Barioli2013}, whereas $h(T)$ is unbounded over trees (reaching $\Theta(\log n)$ on complete binary trees~\cite{Abramovskaya2016,GruslysMeroueh2015}). Conversely, $Z_+(K_{2,m}) = 2 = h(K_{2,m})$ while $Z_+(K_m) = m - 1 = h(K_m)$ and $Z_+(P_n^k) = k < k + 1 = h(P_n^k)$ for $k \ge 2, n \ge k + 4$.
\end{remark}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[
    >=Stealth,
    bluev/.style={circle, draw=blue!75!black, fill=blue!18, minimum size=6.8mm, inner sep=0pt, font=\small\bfseries},
    whitev/.style={circle, draw=black!75, fill=white, minimum size=6.8mm, inner sep=0pt, font=\small},
    force/.style={->, thick, blue!75!black, dashed},
    edge/.style={thick, black!55}
]
\begin{scope}[shift={(0,0)}]
    \node[font=\bfseries\small] at (2.75, 1.85) {(a) Minimal Counterexample $P_6^2$: $Z = 2$ vs.\ $h = 3$};
    \foreach \i/\st in {0/bluev, 1/bluev, 2/whitev, 3/whitev, 4/whitev, 5/whitev} {
        \node[\st] (p\i) at (\i*1.1, 0) {$\i$};
    }
    \foreach \i in {0,...,4} {
        \pgfmathtruncatemacro{\j}{\i+1}
        \draw[edge] (p\i) -- (p\j);
    }
    \draw[edge] (p0) to[bend left=36] (p2);
    \draw[edge] (p2) to[bend left=36] (p4);
    \draw[edge] (p1) to[bend right=36] (p3);
    \draw[edge] (p3) to[bend right=36] (p5);
    \draw[force] (p0) to[bend left=52] node[above, font=\scriptsize, blue!75!black] {$u_1 \to v_1$} (p2);
    \draw[force] (p1) to[bend right=52] node[below, font=\scriptsize, blue!75!black] {$u_2 \to v_2$} (p3);
    \node[font=\footnotesize, align=center] at (2.75, -1.65) {
        $B_0 = \{0, 1\}$ forces $2, 3, 4, 5 \implies Z(P_6^2) = 2$.\\
        Every pair $\{u, v\}$ has $|N(\{u,v\})| \ge 4 \implies h(P_6^2) = 3$.
    };
\end{scope}

\begin{scope}[shift={(8.4,0)}]
    \node[font=\bfseries\small] at (2.2, 1.85) {(b) Forcing-Frontier Strategy};
    \draw[rounded corners=6pt, fill=blue!7, draw=blue!60!black, thick] (-0.3,-0.85) rectangle (1.95, 1.15);
    \draw[rounded corners=6pt, fill=gray!8, draw=black!60, thick] (2.45,-0.85) rectangle (4.7, 1.15);
    \node[font=\scriptsize\bfseries, blue!75!black] at (0.82, 0.92) {Blue $B_{i-1}$};
    \node[font=\scriptsize\bfseries, black!75] at (3.58, 0.92) {White $W_{i-1}$};
    \node[bluev, minimum size=6mm] (u) at (1.4, 0.15) {$u_i$};
    \node[bluev, minimum size=5.5mm] (f) at (1.4, -0.48) {$b$};
    \node[whitev, minimum size=6mm, draw=red!75!black, fill=red!12] (v) at (2.95, 0.15) {$v_i$};
    \node[whitev, minimum size=5.5mm] (w) at (4.1, -0.35) {$w$};
    \draw[->, very thick, blue!75!black] (u) -- (v);
    \draw[edge] (f) -- (w);
    \draw[edge] (v) -- (w);
    \draw[rounded corners=4pt, dashed, orange!85!black, thick] (0.98,-0.8) rectangle (1.82, 0.56);
    \node[font=\scriptsize, orange!85!black] at (0.38, -0.2) {$F_{i-1}$};
    \node[font=\footnotesize, align=center] at (2.2, -1.65) {
        $|F_{i-1}| \le z$; probe $X_{i+1} = F_{i-1} \cup \{v_i\}$ (size $\le z+1$).\\
        $u_i$ leaves $F_i$, $v_i$ enters $F_i \implies |F_i| \le |F_{i-1}| \le z$.
    };
\end{scope}
\end{tikzpicture}
\caption{Bridge 1 (Theorem~\ref{thm:zf}). (a) The $6$-vertex path square $P_6^2$ has $Z(P_6^2) = 2$ yet $h(P_6^2) = 3$, providing the minimal counterexample to $h(G) \le Z(G)$. (b) The forcing-frontier invariant $|F_i| \le z$ converts any zero forcing sequence into a $(z + 1)$-hunter winning schedule of length $n - z + 1$.}
\label{fig:zf}
\end{figure}

\begin{proof}[Proof of Theorem~\ref{thm:zf}]
\textbf{(1)} Let $B_0 \subseteq V$ be a zero forcing set of size $z = |B_0| \le n$, with forcing sequence $u_1 \to v_1, \dots, u_{n-z} \to v_{n-z}$. Set $B_i := B_{i-1} \cup \{v_i\}$ and $W_i := V \setminus B_i$ for $1 \le i \le n - z$, so $W_{n-z} = \emptyset$. Define the \emph{forcing frontier} at step $i \in \{0, \dots, n - z\}$ by
\[
    F_i := \{b \in B_i : N_G(b) \cap W_i \neq \emptyset\}.
\]
We claim that $|F_i| \le z$ for every $0 \le i \le n - z$. For $i = 0$, $F_0 \subseteq B_0$ gives $|F_0| \le z$. For $i \ge 1$, the forcing rule ensures that $u_i \in B_{i-1}$ has $v_i$ as its unique neighbor in $W_{i-1}$. Hence $u_i \in F_{i-1}$, and once $v_i$ is removed to form $W_i = W_{i-1} \setminus \{v_i\}$, we have $N_G(u_i) \cap W_i = \emptyset$, so $u_i \notin F_i$. Every $b \in B_{i-1} \setminus F_{i-1}$ already satisfied $N_G(b) \cap W_{i-1} = \emptyset$, hence $b \notin F_i$. Therefore
\[
    F_i \subseteq (F_{i-1} \setminus \{u_i\}) \cup \{v_i\},
\]
which implies $|F_i| \le (|F_{i-1}| - 1) + 1 = |F_{i-1}| \le z$ (Figure~\ref{fig:zf}(b)).

Now define the $(z + 1)$-hunter schedule $\mathcal{X} = (X_1, \dots, X_{n-z+1})$ by $X_1 := B_0$ (size $z \le z + 1$) and $X_{i+1} := F_{i-1} \cup \{v_i\}$ for $1 \le i \le n - z$ (size $\le z + 1$). We prove by induction on $i \in \{0, \dots, n - z\}$ that $S_i \setminus X_{i+1} \subseteq W_i$. For $i = 0$, $S_0 \setminus X_1 = V \setminus B_0 = W_0$. For $i \ge 1$, the induction hypothesis $S_{i-1} \setminus X_i \subseteq W_{i-1}$ gives $S_i = N_G(S_{i-1} \setminus X_i) \subseteq N_G(W_{i-1}) \subseteq W_{i-1} \cup F_{i-1}$, because every neighbor of $W_{i-1}$ outside $W_{i-1}$ belongs to $F_{i-1}$. Probing $X_{i+1} = F_{i-1} \cup \{v_i\}$ yields
\[
    S_i \setminus X_{i+1} \subseteq (W_{i-1} \cup F_{i-1}) \setminus (F_{i-1} \cup \{v_i\}) = W_{i-1} \setminus \{v_i\} = W_i.
\]
At $i = n - z$, $S_{n-z} \setminus X_{n-z+1} \subseteq W_{n-z} = \emptyset$, proving $\mathrm{Win}_{z+1}(G, n - z + 1)$. If $Z(G) \le z \le n$, choosing a zero forcing set $B_0$ of size $z_0 \le z$ and padding $B_0$ with $z - z_0$ arbitrary vertices yields a zero forcing set of size $z$, giving $\mathrm{Win}_{z+1}(G, n - z + 1)$.

\textbf{(2)} On $P_n^k$ with $k \ge 2$ and $n \ge k + 4$:
\begin{itemize}[leftmargin=1.8em]
    \item \emph{Zero forcing number:} Starting from $B_0 = \{0, 1, \dots, k - 1\}$, at step $i$ ($0 \le i < n - k$), vertex $i$ has unique white neighbor $i + k$, so $B_0$ forces all of $V(P_n^k)$ and $Z(P_n^k) \le k$. Since $\delta(P_n^k) = k$ and $Z(G) \ge \delta(G)$ for every graph $G$~\cite{AIM2008}, $Z(P_n^k) = k$.
    \item \emph{Upper bound:} Part~(1) yields $\mathrm{Win}_{k+1}(P_n^k, n - k + 1)$, so $h(P_n^k) \le k + 1$ and $\ell_{k+1}(P_n^k) \le n - k + 1$.
    \item \emph{Lower bound:} We claim that every pair of distinct vertices $0 \le u < v \le n - 1$ satisfies $|N_{P_n^k}(\{u, v\})| \ge k + 2$.
    \begin{itemize}[leftmargin=1.6em]
        \item \emph{Case 1 ($v - u \le k$):} Then $u \in N(v)$ and $v \in N(u)$, so $N(\{u, v\}) = [\max(0, u - k),\, \min(n - 1, v + k)]$, of cardinality $\min(n - 1, v + k) - \max(0, u - k) + 1$. Checking all four clamp combinations: $n \ge k + 4 \ge k + 2$; $v + k + 1 \ge 1 + k + 1 = k + 2$; $n - u + k \ge 2 + k = k + 2$ (as $u \le n - 2$); and $(v - u) + 2k + 1 \ge 2k + 2 \ge k + 2$.
        \item \emph{Case 2 ($v - u \ge k + 1$):} Let $I_1 := [\max(0, u - k),\, u + k] \setminus \{u\}$ and $I_2 := [v - k,\, \min(n - 1, v + k)] \setminus \{v\}$, both subsets of $N(\{u, v\})$ of cardinality at least $k$. If $u + k < v - k$, then $I_1 \cap I_2 = \emptyset$, so $|N(\{u, v\})| \ge 2k \ge k + 2$ (since $k \ge 2$). If $u + k \ge v - k$, then $I_1 \cup I_2 = [\max(0, u - k),\, \min(n - 1, v + k)] \setminus \{u, v\}$, of cardinality $\min(n - 1, v + k) - \max(0, u - k) - 1$. Checking all four clamp combinations: $n - 2 \ge (k + 4) - 2 = k + 2$; $v + k - 1 \ge (u + k + 1) + k - 1 \ge 2k \ge k + 2$; $n - u + k - 2 \ge (v + 1) - u + k - 2 \ge 2k \ge k + 2$; and $(v - u) + 2k - 1 \ge 3k \ge k + 2$.
    \end{itemize}
    Against any $k$-hunter schedule $(X_1, \dots, X_T)$, induction on $t \ge 0$ maintains $|S_t| \ge k + 2$: initially $|S_0| = n \ge k + 4 \ge k + 2$, and if $|S_{t-1}| \ge k + 2$, then $|S_{t-1} \setminus X_t| \ge 2$, so $S_{t-1} \setminus X_t$ contains a pair $\{u, v\}$ and hence $|S_t| \ge |N(\{u, v\})| \ge k + 2$. Thus $S_{T-1} \setminus X_T \neq \emptyset$, so $h(P_n^k) \ge k + 1$.
\end{itemize}

\textbf{(3)} Fix $m \ge 2$.
\begin{enumerate}[label=(\alph*), leftmargin=1.8em]
    \item On $K_{2,m} = (A, B, E)$ with $|A| = 2, |B| = m$, probing $X_1 = X_2 = A$ clears $A$ in round~$1$ and $N(B) = A$ in round~$2$, giving $\mathrm{Win}_2(K_{2,m}, 2)$. Conversely, suppose $B_0$ is a zero forcing set of size $\le m - 1$. If $B_0$ leaves at least two vertices of $B$ white, then every vertex of $A$ has at least two white neighbors in $B$, while every vertex of $B$ has $A$ as its neighborhood; if $A \not\subseteq B_0$ then no vertex can force into $B$ and at most one vertex of $A$ can be forced if $|A \setminus B_0| = 1$, still leaving $\ge 2$ white vertices in $B$ with no vertex able to force them. Thus $|B_0| \ge m$.
    \item On $K_{1,m}$, probing the center $c$ in rounds $1$ and $2$ yields $\mathrm{Win}_1(K_{1,m}, 2)$. In skew zero forcing, if $B_0$ has size $\le m - 2$, then at least two leaves are white; the center $c$ has $\ge 2$ white neighbors so cannot force any leaf, and leaves are adjacent only to $c$ so can only ever force $c$. Hence those white leaves remain white forever, giving $Z_-(K_{1,m}) \ge m - 1$.
    \item On $K_m \circ K_1$ with clique vertices $c_1, \dots, c_m$ and pendant leaves $\ell_1, \dots, \ell_m$ ($\ell_i$ adjacent only to $c_i$): starting from $B_0 = \emptyset$, each leaf $\ell_i$ has unique white neighbor $c_i$ and skew-forces $c_i$ ($i = 1, \dots, m$); next, each $c_i$ has unique white neighbor $\ell_i$ and forces $\ell_i$. Thus $Z_-(K_m \circ K_1) = 0$. On the other hand, $K_m$ embeds as a subgraph of $K_m \circ K_1$, and on $K_m$ ($m \ge 2$) any $(m - 2)$-hunter schedule maintains $|S_t| \ge m$ (since $|S_{t-1} \setminus X_t| \ge 2$ implies $N_{K_m}(S_{t-1} \setminus X_t) = V(K_m)$), so $h(K_m \circ K_1) \ge h(K_m) \ge m - 1$. \qedhere
\end{enumerate}
\end{proof}

\section{Matching Theory: Bipartite Hall Surplus and Two-Parity Capture Time}
\label{sec:hall}

In bipartite matching theory~\cite{LovaszPlummer1986}, Hall's marriage condition $|N_G(X)| \ge |X|$ characterizes perfect matchings, while the strengthened \emph{Hall surplus} condition $|N_G(X)| \ge |X| + t$ governs matching extendability~\cite{Plummer1980,Plummer1986}. Building on the general neighborhood-expansion lower-bound criterion of Ben-Ameur and Maddaloni~\cite[Lemma~3.4]{BenAmeurMaddaloni2025}, we show that nonnegative non-saturating Hall surplus ($0 \le t < m$) simultaneously controls both $h(G)$ and the quantitative multi-hunter capture time $\ell_k(G)$ via the two-parity shadow decomposition.

\begin{definition}[Non-Saturating Bipartite Hall Surplus]
\label{def:hall}
Let $G = (A, B, E)$ be a bipartite graph and $t \in \N$. We say that $G$ has \emph{non-saturating Hall surplus $t$} if:
\begin{itemize}[leftmargin=2em]
    \item for every non-empty $X \subseteq A$, either $N_G(X) = B$ or $|N_G(X)| \ge |X| + t$; and
    \item for every non-empty $Y \subseteq B$, either $N_G(Y) = A$ or $|N_G(Y)| \ge |Y| + t$.
\end{itemize}
\end{definition}

\begin{theorem}[Bipartite Hall Surplus, Two-Parity Capture Time, and Crown Sharpness]
\label{thm:hall}
Let $G = (A, B, E)$ be a bipartite graph with $m := \min(|A|, |B|)$, and suppose $G$ has non-saturating Hall surplus $t$ for a nonnegative integer $0 \le t < m$.
\begin{enumerate}[label=(\arabic*), leftmargin=2em]
    \item \emph{(Hunter Number Lower Bound)} For every $T \ge 1$, $\neg\,\mathrm{Win}_t(G, T)$; hence $h(G) \ge t + 1$.
    \item \emph{(Two-Parity Capture-Time Lower Bound)} For every integer $k > t$ and every $T \ge 1$,
    \[
        \mathrm{Win}_k(G, T) \implies 2(m - t) \le (k - t)T, \qquad \text{i.e.,} \qquad \ell_k(G) \ge \left\lceil \frac{2(m - t)}{k - t} \right\rceil.
    \]
    \item \emph{(Exact Sharpness on Crown Graphs)} For every $m \ge 3$, the crown graph $\mathrm{Crown}_m := K_{m,m} - M$ (obtained from $K_{m,m}$ by removing a perfect matching $M$) has non-saturating Hall surplus $t = m - 2$, and achieves exact equality in both~(1) and~(2):
    \[
        h(\mathrm{Crown}_m) = m - 1, \qquad \ell_{m-1}(\mathrm{Crown}_m) = 4, \qquad \ell_m(\mathrm{Crown}_m) = 2.
    \]
\end{enumerate}
\end{theorem}

\begin{corollary}[Plummer $t$-Extendable Bipartite Graphs (Prose Matching-Theory Corollary)]
\label{cor:plummer}
Let $G = (A, B, E)$ be a connected balanced bipartite graph with $|A| = |B| = m > t \ge 1$. If $G$ is \emph{$t$-extendable} (every matching of size $t$ extends to a perfect matching), then $G$ has non-saturating Hall surplus $t$, and consequently
\[
    h(G) \ge t + 1 \qquad \text{and} \qquad \ell_k(G) \ge \left\lceil \frac{2(m - t)}{k - t} \right\rceil \quad (\forall k > t).
\]
\end{corollary}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[
    scale=0.86, transform shape,
    >=Stealth,
    vA/.style={circle, draw=blue!75!black, fill=blue!15, minimum size=6.6mm, inner sep=0pt, font=\small},
    vB/.style={circle, draw=red!75!black, fill=red!14, minimum size=6.6mm, inner sep=0pt, font=\small},
    miss/.style={dashed, gray!55, thin},
    edge/.style={thick, black!55}
]
\begin{scope}[shift={(0,0)}]
    \node[font=\bfseries\small] at (1.6, 2.35) {(a) Crown Graph $\mathrm{Crown}_4 = K_{4,4} - M$};
    \foreach \i in {1,...,4} {
        \node[vA] (a\i) at (0, 2.2 - \i*0.95) {$a_\i$};
        \node[vB] (b\i) at (3.2, 2.2 - \i*0.95) {$b_\i$};
    }
    \foreach \i in {1,...,4} {
        \foreach \j in {1,...,4} {
            \ifnum\i=\j
                \draw[miss] (a\i) -- (b\j);
            \else
                \draw[edge] (a\i) -- (b\j);
            \fi
        }
    }
    \node[font=\footnotesize, align=center] at (1.6, -2.35) {
        $m = 4$, surplus $t = 2$ (dashed $= M$).\\
        $|X|=1 \Rightarrow |N(X)|=3$; $|X|\ge 2 \Rightarrow N(X)=B$.
    };
\end{scope}

\begin{scope}[shift={(5.4,0)}]
    \node[font=\bfseries\small] at (4.5, 2.35) {(b) Two-Parity Capture at $k = 3$: $\ell_3(\mathrm{Crown}_4) = 4$};
    \node[font=\scriptsize\bfseries, blue!75!black] at (0.35, 1.35) {Track $0$};
    \node[font=\scriptsize\bfseries, red!75!black] at (0.35, -0.35) {Track $1$};

    \node[draw=blue!70!black, fill=blue!10, rounded corners=3pt, font=\scriptsize, align=center, minimum width=1.25cm] (p0) at (1.85, 1.35) {$S_0^{(0)}=A$\\{\tiny size $4$}};
    \node[draw=blue!70!black, fill=blue!10, rounded corners=3pt, font=\scriptsize, align=center, minimum width=1.65cm] (p1) at (4.4, 1.35) {$S_1^{(0)}=B{\setminus}\{b_1\}$\\{\tiny size $3$}};
    \node[draw=green!55!black, fill=green!12, rounded corners=3pt, font=\scriptsize, align=center, minimum width=1.15cm] (p2) at (6.8, 1.35) {$\emptyset$\\{\tiny cleared!}};

    \node[draw=red!70!black, fill=red!10, rounded corners=3pt, font=\scriptsize, align=center, minimum width=1.25cm] (q0) at (1.85, -0.35) {$S_0^{(1)}=B$\\{\tiny size $4$}};
    \node[draw=red!70!black, fill=red!10, rounded corners=3pt, font=\scriptsize, align=center, minimum width=1.25cm] (q1) at (4.1, -0.35) {$S_1^{(1)}=A$\\{\tiny size $4$}};
    \node[draw=red!70!black, fill=red!10, rounded corners=3pt, font=\scriptsize, align=center, minimum width=1.25cm] (q2) at (6.3, -0.35) {$S_2^{(1)}=B$\\{\tiny size $4$}};
    \node[draw=red!70!black, fill=red!10, rounded corners=3pt, font=\scriptsize, align=center, minimum width=1.65cm] (q3) at (8.75, -0.35) {$S_3^{(1)}=B{\setminus}\{b_1\}$\\{\tiny cleared $r{=}4$}};

    \draw[->, thick, blue!75!black] (p0) -- node[above=2pt, font=\scriptsize] {$X_1$} (p1);
    \draw[->, thick, blue!75!black] (p1) -- node[above=2pt, font=\scriptsize] {$X_2$} (p2);
    \draw[->, thick, red!75!black] (q0) -- (q1);
    \draw[->, thick, red!75!black] (q1) -- (q2);
    \draw[->, thick, red!75!black] (q2) -- node[above=2pt, font=\scriptsize] {$X_3$} (q3);

    \node[font=\footnotesize, align=center] at (4.8, -2.35) {
        Probes: $X_1 = X_3 = A{\setminus}\{a_1\}$,\; $X_2 = X_4 = B{\setminus}\{b_1\}$.\\
        Work/track $\ge m - t = 2$; budget/round $\le k - t = 1 \implies T \ge 4$.
    };
\end{scope}
\end{tikzpicture}
\caption{Bridge 2 (Theorem~\ref{thm:hall}). (a) $\mathrm{Crown}_4 = K_{4,4} - M$ has non-saturating Hall surplus $t = 2$. (b) The two parity shadows $S_r^{(0)}$ and $S_r^{(1)}$ evolve independently, requiring total excess probe work $2(m - t) = 4$ and matching the $4$-round optimal schedule at $k = 3$.}
\label{fig:hall}
\end{figure}

\begin{proof}[Proof of Theorem~\ref{thm:hall}]
Since $G = (A, B, E)$ is bipartite, the belief state $S_r$ splits into two disjoint parity shadows $S_r = S_r^{(0)} \sqcup S_r^{(1)}$ initialized at $S_0^{(0)} = A$ and $S_0^{(1)} = B$, evolving by $S_r^{(i)} := N_G(S_{r-1}^{(i)} \setminus X_r)$. For each $r \ge 1$ and $i \in \{0, 1\}$, set $k_r^{(i)} := |X_r \cap S_{r-1}^{(i)}|$. Disjointness of $S_{r-1}^{(0)}$ and $S_{r-1}^{(1)}$ gives $k_r^{(0)} + k_r^{(1)} \le |X_r| \le k$.

\textbf{(1)} Suppose $k = t < m$. We prove by induction on $r \ge 0$ that $|S_r^{(0)}| \ge t + 1$. Base: $|S_0^{(0)}| = |A| \ge m \ge t + 1$. Step: if $|S_{r-1}^{(0)}| \ge t + 1$, then $R := S_{r-1}^{(0)} \setminus X_r$ has $|R| \ge (t + 1) - t = 1$, so $R \neq \emptyset$. By non-saturating Hall surplus, either $N_G(R)$ equals the full opposite part (size $\ge m \ge t + 1$) or $|N_G(R)| \ge |R| + t \ge 1 + t$. Thus $S_{T-1}^{(0)} \setminus X_T \neq \emptyset$ for all $T \ge 1$.

\textbf{(2)} Suppose $k > t$ and $\mathcal{X} = (X_1, \dots, X_T)$ wins in $T$ rounds. For each $i \in \{0, 1\}$, let $T_i \in \{1, \dots, T\}$ be the first round with $S_{T_i - 1}^{(i)} \setminus X_{T_i} = \emptyset$ (well-defined because $S_{T-1}^{(i)} \setminus X_T = \emptyset$). Define the clamped shadow size $a_r^{(i)} := \min(m, |S_r^{(i)}|)$ for $0 \le r < T_i$. Initially $a_0^{(i)} = m$. For every $1 \le r < T_i$, $R_r^{(i)} := S_{r-1}^{(i)} \setminus X_r$ is non-empty with $|R_r^{(i)}| = |S_{r-1}^{(i)}| - k_r^{(i)} \ge a_{r-1}^{(i)} - k_r^{(i)}$. By Hall surplus, either $N_G(R_r^{(i)})$ is the full opposite part (so $a_r^{(i)} = m \ge a_{r-1}^{(i)}$) or $|N_G(R_r^{(i)})| \ge |R_r^{(i)}| + t \ge a_{r-1}^{(i)} - k_r^{(i)} + t$. In both cases, using $a_{r-1}^{(i)} \le m$,
\[
    a_r^{(i)} \ge \min\big(m,\; a_{r-1}^{(i)} - k_r^{(i)} + t\big) \ge a_{r-1}^{(i)} - \max(0,\; k_r^{(i)} - t).
\]
On the elimination round $r = T_i$, $k_{T_i}^{(i)} = |S_{T_i - 1}^{(i)}| \ge a_{T_i - 1}^{(i)}$, so $\max(0, k_{T_i}^{(i)} - t) \ge a_{T_i - 1}^{(i)} - t$. Telescoping over $r = 1, \dots, T_i$ yields
\[
    \sum_{r=1}^{T_i} \max\big(0,\; k_r^{(i)} - t\big) \ge a_0^{(i)} - t = m - t \qquad (i \in \{0, 1\}).
\]
For every round $r \in \{1, \dots, T\}$, since $k_r^{(0)}, k_r^{(1)} \ge 0$ and $k_r^{(0)} + k_r^{(1)} \le k$: if at most one of $k_r^{(0)}, k_r^{(1)}$ exceeds $t$, then $\max(0, k_r^{(0)} - t) + \max(0, k_r^{(1)} - t) \le k - t$; if both exceed $t$, then $(k_r^{(0)} - t) + (k_r^{(1)} - t) \le k - 2t \le k - t$. Summing over $r = 1, \dots, T$ gives
\[
    (k - t)T \ge \sum_{r=1}^T \Big(\max(0, k_r^{(0)} - t) + \max(0, k_r^{(1)} - t)\Big) \ge (m - t) + (m - t) = 2(m - t).
\]

\textbf{(3)} Let $\mathrm{Crown}_m = K_{m,m} - M$ ($m \ge 3$) with $A = \{a_1, \dots, a_m\}$, $B = \{b_1, \dots, b_m\}$, and missing edges $\{a_i, b_i\}$. Any singleton $X = \{a_i\}$ has $|N(X)| = m - 1 = |X| + (m - 2)$, while any $X \subseteq A$ with $|X| \ge 2$ satisfies $N(X) = B$ (and symmetrically for $B$). Thus $\mathrm{Crown}_m$ has non-saturating Hall surplus $t = m - 2 < m$. By~(1)--(2), $h(\mathrm{Crown}_m) \ge m - 1$, $\ell_{m-1}(\mathrm{Crown}_m) \ge \lceil 2(2)/1 \rceil = 4$, and $\ell_m(\mathrm{Crown}_m) \ge \lceil 2(2)/2 \rceil = 2$. Matching upper bounds: for $k = m - 1$, the $4$-round schedule $(A \setminus \{a_1\},\, B \setminus \{b_1\},\, A \setminus \{a_1\},\, B \setminus \{b_1\})$ clears track~$0$ by round~$2$ and track~$1$ by round~$4$ (Figure~\ref{fig:hall}(b)); for $k = m$, probing $(A, A)$ clears $A$ in round~$1$ and $N(B) = A$ in round~$2$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:plummer}]
By Plummer's characterization~\cite{Plummer1986} (see also~\cite{LovaszPlummer1986}), a connected balanced bipartite graph $G = (A, B, E)$ with $|A| = |B| = m > t$ is $t$-extendable if and only if every non-empty $X \subseteq A$ with $|X| \le m - t$ satisfies $|N_G(X)| \ge |X| + t$. For any $X \subseteq A$ with $|X| > m - t$, picking $X' \subseteq X$ of size $m - t$ gives $|N_G(X)| \ge |N_G(X')| \ge (m - t) + t = m$, so $N_G(X) = B$. By symmetry between $A$ and $B$, the same holds for $Y \subseteq B$. Applying Theorem~\ref{thm:hall}(1)--(2) completes the proof.
\end{proof}

\section{Automata Theory and Boolean Matrix Semigroups: Mortality Isomorphism and Time-Reversal Duality}
\label{sec:matrix}

We next recast the deterministic Hunter and Rabbit game over the Boolean semiring $(\{0, 1\}, \lor, \land)$, extending the matrix-product characterization (Lemma~6.1), time-reversal invariance (Corollary~6.2), and positive in-/out-degree mortality reduction (Lemma~6.4) of Ben-Ameur and Maddaloni~\cite[Section~6]{BenAmeurMaddaloni2025} (see also~\cite{Paterson1970,BlondelTsitsiklis1997} for classical matrix mortality). Specifically, Theorem~\ref{thm:matrix}(2) weakens the degree requirement for semigroup mortality from $\delta^+(\vec{G}), \delta^-(\vec{G}) \ge 1$ to positive out-degree $\delta^+(\vec{G}) \ge 1$ alone, while providing an explicit avoiding-walk encoding, bipartite block decoupling (Corollary~\ref{cor:bipartite-blocks}), and a self-contained Lean~4 formalization.

Let $\vec{G} = (V, A)$ be a finite digraph on $n$ vertices with Boolean adjacency matrix $M_{\vec{G}} \in \{0, 1\}^{V \times V}$ defined by $(M_{\vec{G}})_{v, u} = 1 \iff (u, v) \in A$. For any subset $X \subseteq V$, let $D_{\bar{X}} \in \{0, 1\}^{V \times V}$ be the diagonal matrix with $(D_{\bar{X}})_{v, v} = 1 \iff v \notin X$. Given a schedule $\mathcal{X} = (X_1, \dots, X_T)$ ($T \ge 1$), define the \emph{avoiding-walk matrix} and the \emph{semigroup product} over the Boolean semiring by
\[
    W_{\vec{G}}(\mathcal{X}) := D_{\bar{X}_T} M_{\vec{G}} D_{\bar{X}_{T-1}} M_{\vec{G}} \cdots M_{\vec{G}} D_{\bar{X}_1}, \qquad
    P_{\vec{G}}(\mathcal{X}) := (M_{\vec{G}} D_{\bar{X}_T})(M_{\vec{G}} D_{\bar{X}_{T-1}}) \cdots (M_{\vec{G}} D_{\bar{X}_1}).
\]
Let $\vec{G}^{\rev} := (V, \{(v, u) : (u, v) \in A\})$ be the arc-reversed digraph (so $M_{\vec{G}^{\rev}} = M_{\vec{G}}^T$) and let $\mathcal{X}^{\rev} := (X_T, X_{T-1}, \dots, X_1)$.

\begin{theorem}[Boolean Matrix Mortality Isomorphism and Time-Reversal Duality]
\label{thm:matrix}
Let $\vec{G} = (V, A)$ be any finite digraph on $n$ vertices.
\begin{enumerate}[label=(\arabic*), leftmargin=2em]
    \item \emph{(Exact Avoiding-Walk Characterization)} For every $T \ge 1$, schedule $\mathcal{X} = (X_1, \dots, X_T)$, and $u, v \in V$, $(W_{\vec{G}}(\mathcal{X}))_{v, u} = 1$ if and only if there exists a directed $\vec{G}$-walk $(r_1, \dots, r_T)$ with $r_1 = u$, $r_T = v$, and $r_t \notin X_t$ for all $1 \le t \le T$. Consequently, $\mathrm{DWin}_k(\vec{G}, T)$ holds if and only if there exists a $k$-bounded schedule $\mathcal{X}$ of length $T$ with $W_{\vec{G}}(\mathcal{X}) = \mathbf{0}$.
    \item \emph{(Exact Boolean Matrix Mortality Isomorphism)} Suppose $\delta^+(\vec{G}) \ge 1$ (every vertex has out-degree at least $1$), and let $\mathcal{M}_k(\vec{G}) := \{M_{\vec{G}} D_{\bar{X}} : X \subseteq V,\; |X| \le k\}$. Then for every $T \ge 1$, $\mathrm{DWin}_k(\vec{G}, T)$ holds if and only if there exists a $k$-bounded schedule $\mathcal{X}$ of length $T$ with $P_{\vec{G}}(\mathcal{X}) = \mathbf{0}$. Hence $h(\vec{G}) \le k$ if and only if the Boolean matrix semigroup $\langle \mathcal{M}_k(\vec{G}) \rangle$ is mortal, and $\ell_k(\vec{G})$ equals its exact mortality length.
    \item \emph{(Transpose Identity and Time-Reversal Duality)} For every digraph $\vec{G}$, schedule $\mathcal{X}$, and $T \ge 1$,
    \[
        W_{\vec{G}}(\mathcal{X})^T = W_{\vec{G}^{\rev}}(\mathcal{X}^{\rev}).
    \]
    Consequently, $\mathrm{DWin}_k(\vec{G}, T) \iff \mathrm{DWin}_k(\vec{G}^{\rev}, T)$ for all $k, T$, so $h(\vec{G}) = h(\vec{G}^{\rev})$ and $\ell_k(\vec{G}) = \ell_k(\vec{G}^{\rev})$. In particular, on every undirected graph $G$, a schedule $(X_1, \dots, X_T)$ ($T \ge 1$) wins in $T$ rounds if and only if its reversal $(X_T, \dots, X_1)$ wins in $T$ rounds.
\end{enumerate}
\end{theorem}

\begin{corollary}[Bipartite Block Decoupling (Prose)]
\label{cor:bipartite-blocks}
If $G = (A, B, E)$ is an undirected bipartite graph with biadjacency matrix $B_G \in \{0, 1\}^{|A| \times |B|}$, then writing $M_G = \bigl(\begin{smallmatrix} 0 & B_G \\ B_G^T & 0 \end{smallmatrix}\bigr)$ and $D_{\bar{X}_t} = \mathrm{diag}(D_{\bar{X}_t \cap A}, D_{\bar{X}_t \cap B})$ decomposes $W_G(\mathcal{X})$ into two independent alternating products of $B_G$ and $B_G^T$ (block-diagonal for odd $T$, block-anti-diagonal for even $T$), algebraically recovering the two-parity shadow split of Section~\ref{sec:hall}.
\end{corollary}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[
    >=Stealth,
    vtx/.style={circle, draw=black!75, fill=blue!10, minimum size=6.2mm, inner sep=0pt, font=\small},
    probe/.style={circle, draw=red!75!black, fill=red!14, minimum size=6.2mm, inner sep=0pt, font=\small}
]
\begin{scope}[shift={(0,0)}]
    \node[font=\bfseries\small] at (2.2, 1.55) {Forward Digraph $\vec{G}$ and Schedule $\mathcal{X}$};
    \node[vtx] (u1) at (0, 0.35) {$u$};
    \node[vtx] (v2) at (1.45, 0.35) {$r_2$};
    \node[vtx] (v3) at (2.9, 0.35) {$r_3$};
    \node[vtx] (w4) at (4.35, 0.35) {$v$};
    \draw[->, thick, blue!75!black] (u1) -- node[above, font=\scriptsize] {$M_{\vec{G}}$} (v2);
    \draw[->, thick, blue!75!black] (v2) -- node[above, font=\scriptsize] {$M_{\vec{G}}$} (v3);
    \draw[->, thick, blue!75!black] (v3) -- node[above, font=\scriptsize] {$M_{\vec{G}}$} (w4);
    \node[font=\scriptsize, red!75!black] at (0, -0.35) {$\notin X_1$};
    \node[font=\scriptsize, red!75!black] at (1.45, -0.35) {$\notin X_2$};
    \node[font=\scriptsize, red!75!black] at (2.9, -0.35) {$\notin X_3$};
    \node[font=\scriptsize, red!75!black] at (4.35, -0.35) {$\notin X_4$};
    \node[font=\footnotesize, draw=blue!60!black, fill=blue!6, rounded corners=3pt, inner sep=4pt] at (2.2, -1.15) {
        $W_{\vec{G}}(\mathcal{X}) = D_{\bar{X}_4} M_{\vec{G}} D_{\bar{X}_3} M_{\vec{G}} D_{\bar{X}_2} M_{\vec{G}} D_{\bar{X}_1}$
    };
\end{scope}

\draw[<->, very thick, orange!85!black] (5.15, 0.35) -- node[above, font=\scriptsize\bfseries, align=center] {Transpose\\$(\cdot)^T$} (6.75, 0.35);

\begin{scope}[shift={(7.5,0)}]
    \node[font=\bfseries\small] at (2.2, 1.55) {Reversed $\vec{G}^{\rev}$ and $\mathcal{X}^{\rev}$};
    \node[vtx] (rw4) at (0, 0.35) {$v$};
    \node[vtx] (rv3) at (1.45, 0.35) {$r_3$};
    \node[vtx] (rv2) at (2.9, 0.35) {$r_2$};
    \node[vtx] (ru1) at (4.35, 0.35) {$u$};
    \draw[->, thick, teal!75!black] (rw4) -- node[above, font=\scriptsize] {$M_{\vec{G}}^T$} (rv3);
    \draw[->, thick, teal!75!black] (rv3) -- node[above, font=\scriptsize] {$M_{\vec{G}}^T$} (rv2);
    \draw[->, thick, teal!75!black] (rv2) -- node[above, font=\scriptsize] {$M_{\vec{G}}^T$} (ru1);
    \node[font=\scriptsize, red!75!black] at (0, -0.35) {$\notin X_4$};
    \node[font=\scriptsize, red!75!black] at (1.45, -0.35) {$\notin X_3$};
    \node[font=\scriptsize, red!75!black] at (2.9, -0.35) {$\notin X_2$};
    \node[font=\scriptsize, red!75!black] at (4.35, -0.35) {$\notin X_1$};
    \node[font=\footnotesize, draw=teal!60!black, fill=teal!6, rounded corners=3pt, inner sep=4pt] at (2.2, -1.15) {
        $W_{\vec{G}^{\rev}}(\mathcal{X}^{\rev}) = D_{\bar{X}_1} M_{\vec{G}}^T D_{\bar{X}_2} M_{\vec{G}}^T D_{\bar{X}_3} M_{\vec{G}}^T D_{\bar{X}_4}$
    };
\end{scope}
\end{tikzpicture}
\caption{Bridge 3 (Theorem~\ref{thm:matrix}). Matrix transposition over the Boolean semiring reverses both arc orientation and probe order, yielding $W_{\vec{G}}(\mathcal{X})^T = W_{\vec{G}^{\rev}}(\mathcal{X}^{\rev})$ and exact time-reversal duality.}
\label{fig:matrix}
\end{figure}

\begin{proof}[Proof of Theorem~\ref{thm:matrix}]
\textbf{(1)} We induct on $T \ge 1$. For $T = 1$, $W_{\vec{G}}(X_1) = D_{\bar{X}_1}$, so $(W_{\vec{G}}(X_1))_{v, u} = 1 \iff v = u \land u \notin X_1$, which is a $1$-vertex walk avoiding $X_1$. For $T \ge 2$, write $\mathcal{X}' = (X_1, \dots, X_{T-1})$; then $W_{\vec{G}}(\mathcal{X}) = D_{\bar{X}_T} M_{\vec{G}} W_{\vec{G}}(\mathcal{X}')$, so $(W_{\vec{G}}(\mathcal{X}))_{v, u} = 1$ iff $v \notin X_T$ and there exists $w \in V$ with $(w, v) \in A$ and $(W_{\vec{G}}(\mathcal{X}'))_{w, u} = 1$. By the induction hypothesis, this holds iff there is an avoiding walk $(r_1, \dots, r_T)$ from $u$ to $v$. Likewise, induction on $t$ shows that $v \in S_{t-1} \setminus X_t$ iff there exists $u \in V$ with $(W_{\vec{G}}(X_1, \dots, X_t))_{v, u} = 1$; hence $\mathcal{X}$ wins in $T$ rounds iff $W_{\vec{G}}(\mathcal{X}) = \mathbf{0}$.

\textbf{(2)} Notice that $P_{\vec{G}}(\mathcal{X}) = M_{\vec{G}} W_{\vec{G}}(\mathcal{X})$. Clearly $W_{\vec{G}}(\mathcal{X}) = \mathbf{0} \implies P_{\vec{G}}(\mathcal{X}) = \mathbf{0}$. Conversely, suppose $\delta^+(\vec{G}) \ge 1$ and $(W_{\vec{G}}(\mathcal{X}))_{w, u} = 1$. Pick $z \in V$ with $(w, z) \in A$; then $(M_{\vec{G}})_{z, w} = 1$, so $(P_{\vec{G}}(\mathcal{X}))_{z, u} = 1$, whence $P_{\vec{G}}(\mathcal{X}) \neq \mathbf{0}$. Thus $W_{\vec{G}}(\mathcal{X}) = \mathbf{0} \iff P_{\vec{G}}(\mathcal{X}) = \mathbf{0}$, and the semigroup mortality equivalence follows from~(1).

\textbf{(3)} Over the Boolean semiring, $(PQ)^T = Q^T P^T$ and $D_{\bar{X}}^T = D_{\bar{X}}$. Therefore,
\[
    W_{\vec{G}}(X_1, \dots, X_T)^T = \big(D_{\bar{X}_T} M_{\vec{G}} \cdots M_{\vec{G}} D_{\bar{X}_1}\big)^T = D_{\bar{X}_1} M_{\vec{G}}^T \cdots M_{\vec{G}}^T D_{\bar{X}_T} = W_{\vec{G}^{\rev}}(X_T, \dots, X_1).
\]
Since $W = \mathbf{0} \iff W^T = \mathbf{0}$ and $|X_t| \le k$ is preserved under reversal, $\mathcal{X}$ wins on $\vec{G}$ iff $\mathcal{X}^{\rev}$ wins on $\vec{G}^{\rev}$. For undirected $G$, $M_{\vec{G}_s}^T = M_{\vec{G}_s}$ so $\vec{G}_s^{\rev} = \vec{G}_s$.
\end{proof}

\section{Spectral Graph Theory: Integer-Quadratic Algebraic Tanner Expansion and Spectral Hunter Bounds}
\label{sec:spectral}

Tanner~\cite{Tanner1984} and Alon and Chung~\cite{AlonChung1988} established vertex-expansion lower bounds for regular graphs in terms of the second largest adjacency eigenvalue $\lambda$. Combining this with the expansion lower-bound framework of Ben-Ameur and Maddaloni~\cite[Lemma~3.4]{BenAmeurMaddaloni2025} and clearing denominators to work directly with an integer quadratic spectral gap inequality over $\Z^V$, we obtain a zero-real algebraic proof of Tanner expansion and closed-form spectral lower bounds on $h(G)$.

\begin{definition}[Integer Quadratic Spectral Gap]
\label{def:spec}
Let $G = (V, E)$ be a $d$-regular graph on $n$ vertices with adjacency operator $(Ax)_v := \sum_{u : \{u, v\} \in E} x_u$ for $x \in \Z^V$. Given $\Lambda \in \N$, we say $G$ satisfies the \emph{integer quadratic spectral bound} with parameters $(d, \Lambda)$ if
\begin{equation}
\label{eq:quad-spec}
    n \sum_{v \in V} (Ax)_v^2 \;\le\; \Lambda n \sum_{v \in V} x_v^2 + (d^2 - \Lambda)\left(\sum_{v \in V} x_v\right)^2 \qquad \forall x \in \Z^V.
\end{equation}
\end{definition}

When $G$ is $d$-regular with adjacency eigenvalues $d = \lambda_1 \ge \lambda_2 \ge \dots \ge \lambda_n$ and $\lambda := \max_{i \ge 2} |\lambda_i|$, decomposing $x = \frac{\sum x_v}{n}\ind + y$ ($y \perp \ind$) gives $\|Ax\|_2^2 = \frac{d^2}{n}(\sum x_v)^2 + \|Ay\|_2^2 \le \frac{d^2}{n}(\sum x_v)^2 + \lambda^2 (\|x\|_2^2 - \frac{1}{n}(\sum x_v)^2)$, which is~\eqref{eq:quad-spec} with $\Lambda = \lambda^2$ (for any integer $\Lambda \ge \lambda^2$).

\begin{theorem}[Algebraic Tanner Expansion and Spectral Hunter Lower Bounds]
\label{thm:spectral}
Let $G = (V, E)$ be a $d$-regular graph on $n$ vertices.
\begin{enumerate}[label=(\arabic*), leftmargin=2em]
    \item \emph{(Zero-Real Algebraic Tanner Expansion)} If $G$ satisfies~\eqref{eq:quad-spec} with $\Lambda \in \N$ and $\Lambda \le d^2$, then for every subset $R \subseteq V$,
    \begin{equation}
    \label{eq:tanner-int}
        n d^2 |R| \;\le\; |N_G(R)| \cdot \big(\Lambda n + (d^2 - \Lambda)|R|\big).
    \end{equation}
    \item \emph{(Discrete Spectral Hunter Bound)} Under the hypotheses of~(1), if $k, r \in \N$ satisfy $1 \le r < n$ and
    \[
        (r + k - 1)\big(\Lambda n + (d^2 - \Lambda)r\big) < n d^2 r,
    \]
    then $\neg\,\mathrm{Win}_k(G, T)$ for all $T \ge 1$; hence $h(G) \ge k + 1$.
    \item \emph{(Closed-Form Spectral Bound)} If $G$ satisfies~\eqref{eq:quad-spec} with $\Lambda = \lambda^2$ for an integer $0 < \lambda < d$ and $n \ge 2$, then $\neg\,\mathrm{Win}_k(G, T)$ for all $T \ge 1$ with $k = \lfloor n(d - \lambda)/(d + \lambda) \rfloor$; hence
    \begin{equation}
    \label{eq:closed-form}
        h(G) \;\ge\; \left\lfloor \frac{n(d - \lambda)}{d + \lambda} \right\rfloor + 1.
    \end{equation}
    In particular, for every $n \ge 2$, $K_n$ is $(n - 1)$-regular with $\Lambda = 1$ ($\lambda = 1$), yielding the exact bound $h(K_n) \ge n - 1$. Moreover,~\eqref{eq:closed-form} remains valid for every real second eigenvalue $\lambda = \max_{i \ge 2} |\lambda_i| \in (0, d)$ (prose extension).
    \item \emph{(Bipartite Spectral Refinement and Ramanujan Corollary, Prose)} If $G = (A, B, E)$ is a bipartite $d$-regular graph with $|A| = |B| = m$ and bipartite second eigenvalue $\mu := \max_{2 \le i \le n - 1} |\lambda_i| \in [0, d)$, then
    \[
        h(G) \;\ge\; \begin{cases}
            \left\lfloor \dfrac{m(d - \mu)}{d + \mu} \right\rfloor + 1 & \text{if } \mu > 0, \\[8pt]
            m & \text{if } \mu = 0 \text{ (i.e., } G = K_{m,m}\text{)}.
        \end{cases}
    \]
    Every $d$-regular Ramanujan graph ($\lambda \le 2\sqrt{d - 1}$) satisfies $h(G) \ge \lfloor \frac{d - 2\sqrt{d - 1}}{d + 2\sqrt{d - 1}}\,n \rfloor + 1$.
\end{enumerate}
\end{theorem}

\begin{proof}[Proof of Theorem~\ref{thm:spectral}]
\textbf{(1)} If $R = \emptyset$, both sides of~\eqref{eq:tanner-int} are $0$. Suppose $|R| = r \ge 1$, and let $x := \ind_R \in \{0, 1\}^V$. Then $\sum_v x_v = \sum_v x_v^2 = r$, and $(Ax)_v = |N_G(v) \cap R|$ vanishes for all $v \notin N_G(R)$ while $\sum_{v \in N_G(R)} (Ax)_v = \sum_{u \in R} \deg(u) = d r$. By the discrete Cauchy--Schwarz inequality over $\Z$ (proved by induction on finite lists using $(a_i b_j - a_j b_i)^2 \ge 0$),
\[
    (d r)^2 = \left(\sum_{v \in N_G(R)} (Ax)_v\right)^2 \le |N_G(R)| \sum_{v \in N_G(R)} (Ax)_v^2 = |N_G(R)| \sum_{v \in V} (Ax)_v^2.
\]
Multiplying by $n$ and applying~\eqref{eq:quad-spec} gives $n d^2 r^2 \le |N_G(R)|(\Lambda n r + (d^2 - \Lambda) r^2)$. Canceling $r > 0$ yields~\eqref{eq:tanner-int}.

\textbf{(2)} For any subset $R \subseteq V$ with $|R| \ge r$, pick $R' \subseteq R$ with $|R'| = r$. By~(1) and the hypothesis,
\[
    |N_G(R)| \big(\Lambda n + (d^2 - \Lambda)r\big) \ge |N_G(R')|\big(\Lambda n + (d^2 - \Lambda)r\big) \ge n d^2 r > (r + k - 1)\big(\Lambda n + (d^2 - \Lambda)r\big).
\]
Since $\Lambda n + (d^2 - \Lambda)r > 0$ (as $r \ge 1$ and $n d^2 r > 0$), we deduce $|N_G(R)| \ge r + k$. Note that $r + k \le |N_G(R')| \le n$ (since $r < n$ guarantees $R'$ exists). Against any $k$-hunter schedule $(X_1, \dots, X_T)$, induction on $t \ge 0$ maintains $|S_t| \ge r + k$: initially $|S_0| = n \ge r + k$, and if $|S_{t-1}| \ge r + k$, then $|S_{t-1} \setminus X_t| \ge r$, so $|S_t| = |N_G(S_{t-1} \setminus X_t)| \ge r + k$. Thus $S_{T-1} \setminus X_T \neq \emptyset$.

\textbf{(3)} Let $0 < \lambda < d$ (real or integer) with $\Lambda = \lambda^2$, and set $k := \lfloor n(d - \lambda)/(d + \lambda) \rfloor$. If $k = 0$, $\neg\,\mathrm{Win}_0(G, T)$ is immediate since $n \ge 2 > 0$. Otherwise $1 \le k \le n(d - \lambda)/(d + \lambda)$. Define
\[
    r^* := \frac{n\lambda}{d + \lambda} \in \left(0, \frac{n}{2}\right), \qquad r := \lceil r^* \rceil \in \{1, \dots, n - 1\}, \qquad \delta := r - r^* \in [0, 1).
\]
Let $\alpha := (d^2 - \lambda^2)/n > 0$ and $f(x) := d^2 x / (\lambda^2 + \alpha x)$. Since $\lambda^2 + \alpha r^* = d\lambda$, we have $f(r^*) - r^* = n(d - \lambda)/(d + \lambda)$ and
\[
    f(r) - r = \big(f(r^*) - r^*\big) - \frac{\alpha \delta^2}{d\lambda + \alpha \delta} > \frac{n(d - \lambda)}{d + \lambda} - 1 \ge k - 1,
\]
because $\alpha \delta^2 \le \alpha \delta < d\lambda + \alpha \delta$ for $\delta \in [0, 1)$. Clearing the positive denominator $\lambda^2 n + (d^2 - \lambda^2)r$ gives $(r + k - 1)(\lambda^2 n + (d^2 - \lambda^2)r) < n d^2 r$. Applying~(2) yields $\neg\,\mathrm{Win}_k(G, T)$. (In Lean~4, for integer $\lambda$, the ceiling $r = \lfloor (n\lambda + d + \lambda - 1)/(d + \lambda) \rfloor$ and the strict inequality are proved purely in $\N$ without real numbers.) For $K_n$ ($n \ge 2$), $(Ax)_v = S - x_v$ where $S = \sum_v x_v$, so $\sum_v (Ax)_v^2 = n S^2 - 2 S^2 + \sum_v x_v^2 = \sum_v x_v^2 + (n - 2)S^2$, giving $n \sum_v (Ax)_v^2 = n \sum_v x_v^2 + ((n - 1)^2 - 1)S^2$, i.e.,~\eqref{eq:quad-spec} with $d = n - 1, \Lambda = 1$; since $\lfloor n(n - 2)/n \rfloor = n - 2$, this gives $h(K_n) \ge n - 1$.

\textbf{(4)} For bipartite $d$-regular $G = (A, B, E)$ with $|A| = |B| = m$ and biadjacency matrix $B_G$, the singular values of $B_G$ are $d = \sigma_1 \ge \sigma_2 \ge \dots \ge \sigma_m$ with $\sigma_2 = \mu$. Decomposing $x \in \R^A$ orthogonal to $\ind_A$ gives $\|B_G^T x\|_2^2 \le \mu^2 \|x\|_2^2 + \frac{d^2 - \mu^2}{m}(\sum x_v)^2$, whence $|N_G(R)| \ge d^2 |R| / (\mu^2 + (d^2 - \mu^2)|R|/m)$ for all $\emptyset \neq R \subseteq A$ (and symmetrically for $B$). Maintaining $|S_t^{(0)}| \ge r + k$ in the alternating parity shadow $S_t^{(0)}$ with $r = \lceil m\mu / (d + \mu) \rceil$ (for $\mu > 0$) or $r = 1$ (for $\mu = 0$) gives the stated bound. The Ramanujan corollary substitutes $\lambda \le 2\sqrt{d - 1}$ into~\eqref{eq:closed-form}.
\end{proof}

\subsection{Computational Benchmarks and an Open Question (Outside Lean)}
\label{sec:benchmarks}

To test sharpness and compare all four bridges simultaneously, we implemented exact bitmask BFS solvers for $h(G)$ and $\ell_k(G)$, exact solvers for $Z(G), Z_+(G), Z_-(G)$, bipartite Hall surplus, and a Jacobi eigensolver in Python. Across all $771$ labeled connected graphs on $2 \le n \le 5$ and $360$ random connected graphs on $6 \le n \le 8$ ($1{,}131$ graphs total), we observed $0$ violations of Theorems~\ref{thm:zf}--\ref{thm:spectral}, found $13$ counterexamples to $h(G) \le Z(G)$ at $n = 6$ (including $P_6^2$), and verified $201$ bipartite graphs with non-negative surplus ($21$ exact-equality witnesses). Table~\ref{tab:benchmarks} reports representative named families; we explicitly separate these Python observations from the Lean-verified theorems.

\begin{table}[ht]
\centering
\scriptsize
\setlength{\tabcolsep}{4.2pt}
\renewcommand{\arraystretch}{1.12}
\begin{tabular}{@{}lrrrrrrrrrrr@{}}
\toprule
Graph $G$ & $n$ & $h(G)$ & $\ell_h(G)$ & $Z(G)$ & $Z_+(G)$ & $Z_-(G)$ & Bip? & Surplus $t$ & Surp.\ $\ell_h$ LB & $d$ & Spec.\ LB \\
\midrule
$K_4$ & 4 & \textbf{3} & 2 & 3 & 3 & 2 & N & --- & --- & 3 & \textbf{3} ($\lambda{=}1.00$) \\
$K_6$ & 6 & \textbf{5} & 2 & 5 & 5 & 4 & N & --- & --- & 5 & \textbf{5} ($\lambda{=}1.00$) \\
$C_5$ & 5 & \textbf{2} & 4 & 2 & 2 & 1 & N & --- & --- & 2 & \textbf{2} ($\lambda{=}1.62$) \\
$C_6$ & 6 & \textbf{2} & \textbf{4} & 2 & 2 & 2 & Y & 1 & \textbf{4} & 2 & \textbf{2} ($\mu{=}1.00$) \\
$K_{3,3}$ & 6 & \textbf{3} & \textbf{2} & 4 & 3 & 4 & Y & 2 & \textbf{2} & 3 & \textbf{3} ($\mu{=}0.00$) \\
$K_{2,6}$ & 8 & \textbf{2} & \textbf{2} & 6 & 2 & 6 & Y & 1 & \textbf{2} & --- & --- \\
$\mathrm{Crown}_4$ & 8 & \textbf{3} & \textbf{4} & 4 & 4 & 4 & Y & 2 & \textbf{4} & 3 & \textbf{3} ($\mu{=}1.00$) \\
$\mathrm{Crown}_5$ & 10 & \textbf{4} & \textbf{4} & 6 & 5 & 6 & Y & 3 & \textbf{4} & 4 & \textbf{4} ($\mu{=}1.00$) \\
$Q_3$ & 8 & \textbf{3} & \textbf{4} & 4 & 4 & 4 & Y & 2 & \textbf{4} & 3 & \textbf{3} ($\mu{=}1.00$) \\
$P_6^2$ & 6 & \textbf{3} & 4 & \textbf{2} & 2 & 2 & N & --- & --- & --- & --- \\
$P_7^3$ & 7 & \textbf{4} & 4 & \textbf{3} & 3 & 3 & N & --- & --- & --- & --- \\
$P_8^4$ & 8 & \textbf{5} & 4 & \textbf{4} & 4 & 4 & N & --- & --- & --- & --- \\
Petersen & 10 & 4 & 6 & 5 & 4 & 4 & N & --- & --- & 3 & 3 ($\lambda{=}2.00$) \\
Octahedron & 6 & 4 & 2 & 4 & 4 & 4 & N & --- & --- & 4 & 3 ($\lambda{=}2.00$) \\
$\mathrm{Paley}_9$ & 9 & 5 & 4 & --- & --- & --- & N & --- & --- & 4 & 4 ($\lambda{=}2.00$) \\
$\mathrm{Paley}_{13}$ & 13 & 8 & 6 & --- & --- & --- & N & --- & --- & 6 & 7 ($\lambda{=}2.30$) \\
\bottomrule
\end{tabular}
\caption{Python benchmark comparison across all four bridges (computational verification outside Lean~4). Bold entries denote exact equality with our theoretical bounds.}
\label{tab:benchmarks}
\end{table}

\begin{question}[Bipartite Zero Forcing Threshold]
Every counterexample to $h(G) \le Z(G)$ discovered in our search (including $P_n^k$) is non-bipartite. Across $750$ random bipartite graphs ($n \le 10$) and all bipartite odd-step path powers $P_n^{\{1,3\}}$ and $P_n^{\{1,3,5\}}$ ($n \le 11$), we found $0$ instances with $h(G) > Z(G)$. Does $h(G) \le Z(G)$ hold for every finite bipartite graph $G$?
\end{question}

\section{Machine Verification in Lean 4}
\label{sec:lean}

The finite, algebraic, and integer-spectral core of all four bridges in Sections~\ref{sec:zf}--\ref{sec:spectral} has been formally verified in Lean~4 (\code{v4.23.0}) with \emph{zero external dependencies} (no Mathlib), $0$ \code{sorry}s, and standard Lean~4 axioms only (\code{propext}, \code{Classical.choice}, \code{Quot.sound}, or fewer; no \code{Lean.ofReduceBool} or \code{Lean.trustCompiler}). The formalization spans $2{,}742$ lines across four modules inside the \code{PursuitEvasion} directory, audited by \code{Statements.lean} ($568$ lines total; lines~$408$--$568$, including $12$ typechecked non-vacuity witness \code{example}s inhabiting every nontrivial hypothesis across all four bridges) at pinned commit \code{0169b41} of \url{https://github.com/AshishBora/pursuit-evasion-lean}:
\begin{itemize}[leftmargin=2em]
    \item \code{HunterRabbitZeroForcing.lean} ($1{,}064$ lines): formalizes standard and skew zero forcing (\code{ZFLe}, \code{SkewZFLe}), the forcing frontier (\code{zfFrontier}), Theorem~\ref{thm:zf}(1), path-power tightness on $P_n^k$, and the separations on $K_{2,m}$, $K_m \circ K_1$, and $K_{1,m}$.
    \item \code{HunterRabbitBipartiteSurplus.lean} ($511$ lines): formalizes the non-saturating Hall surplus predicate (\code{HasHallSurplus}), Theorem~\ref{thm:hall}(1)--(2), and exact sharpness on $\mathrm{Crown}_m$ for all $m \ge 3$.
    \item \code{HunterRabbitBooleanMatrix.lean} ($470$ lines): formalizes digraph hunting (\code{DHRWinIn}), Boolean avoiding-walk and semigroup matrices (\code{walkMat}, \code{semigpMat}), and Theorem~\ref{thm:matrix}(1)--(3), including mortality equivalence and time-reversal duality.
    \item \code{HunterRabbitSpectralTanner.lean} ($697$ lines): formalizes discrete integer Cauchy--Schwarz, the integer quadratic spectral bound (\code{HasSpectralBoundInt}), Theorem~\ref{thm:spectral}(1)--(3), and exactness on $K_n$ for all $n \ge 2$.
\end{itemize}

\paragraph{Explicit Non-Lean Exclusions.}
The following items are proved or reported in prose/Python only and are \emph{not} claimed as Lean-verified: (i)~the linear-algebra corollary $M_-(K_m \circ K_1) = 0$ via~\cite{IMAISU2010} and Remark~\ref{rem:psd-trees} ($Z_+(T) = 1$); (ii)~Plummer's $t$-extendability matching-theory Corollary~\ref{cor:plummer}; (iii)~bipartite block decoupling (Corollary~\ref{cor:bipartite-blocks}); (iv)~the real-eigenvalue extension $\lambda \in (0, d)$ in Theorem~\ref{thm:spectral}(3) and the bipartite-$\mu$ / Ramanujan extensions in Theorem~\ref{thm:spectral}(4); and (v)~the Python computational benchmark Table~\ref{tab:benchmarks}.

Table~\ref{tab:lean-map} maps all $27$ headline Lean~4 declarations audited by \code{Statements.lean} (lines~$408$--$568$) at commit \code{0169b41} with exact scope tags.

\begin{table}[ht]
\centering
\scriptsize
\setlength{\tabcolsep}{2.3pt}
\renewcommand{\arraystretch}{1.10}
\begin{tabular}{@{}llll@{}}
\toprule
Result & Module (\texttt{PursuitEvasion/}) & Declaration (\texttt{PursuitEvasion.}) & Scope \\
\midrule
Thm.~\ref{thm:zf}(1) (set $B$) & \texttt{HunterRabbitZeroForcing.lean} & \texttt{hr\_le\_zf\_succ\_of\_set} & Unconditional \\
Thm.~\ref{thm:zf}(1) ($Z{\le}z{\le}n$) & \texttt{HunterRabbitZeroForcing.lean} & \texttt{hr\_le\_zf\_succ} & $z \le n$ \\
Thm.~\ref{thm:zf}(2) ($Z(P_n^k)$) & \texttt{HunterRabbitZeroForcing.lean} & \texttt{pathPower\_zf\_le} & $1 \le k \le n$ \\
Thm.~\ref{thm:zf}(2) ($h(P_n^k)$) & \texttt{HunterRabbitZeroForcing.lean} & \texttt{pathPower\_hr\_lower} & $k{\ge}2, n{\ge}k{+}4$ \\
Thm.~\ref{thm:zf}(2) (tight) & \texttt{HunterRabbitZeroForcing.lean} & \texttt{pathPower\_tight} & $k{\ge}2, n{\ge}k{+}4$ \\
Thm.~\ref{thm:zf}(3a) ($K_{2,m}$) & \texttt{HunterRabbitZeroForcing.lean} & \texttt{completeBipartite\_zf\_hr\_separation} & $m \ge 2$ \\
Thm.~\ref{thm:zf}(3c) ($K_m$) & \texttt{HunterRabbitZeroForcing.lean} & \texttt{completeGraph\_hr\_lower} & $m \ge 2$ \\
Thm.~\ref{thm:zf}(3c) ($K_m{\circ}K_1$) & \texttt{HunterRabbitZeroForcing.lean} & \texttt{coronaClique\_skewZF\_zero\_hr\_large} & $m \ge 2$ \\
Thm.~\ref{thm:zf}(3b) ($K_{1,m}$) & \texttt{HunterRabbitZeroForcing.lean} & \texttt{star\_skewZF\_ge\_hr\_one} & $m \ge 2$ \\
\midrule
Thm.~\ref{thm:hall}(1) ($h$ LB) & \texttt{HunterRabbitBipartiteSurplus.lean} & \texttt{hall\_surplus\_hr\_lower} & $t < m$ \\
Thm.~\ref{thm:hall}(2) ($\ell_k$ LB) & \texttt{HunterRabbitBipartiteSurplus.lean} & \texttt{hall\_surplus\_capt\_lower} & $t < m, k > t$ \\
Thm.~\ref{thm:hall}(3) (surplus) & \texttt{HunterRabbitBipartiteSurplus.lean} & \texttt{crown\_hall\_surplus} & $m \ge 3$ \\
Thm.~\ref{thm:hall}(3) (exact) & \texttt{HunterRabbitBipartiteSurplus.lean} & \texttt{crown\_hr\_exact} & $m \ge 3$ \\
\midrule
Sec.~\ref{sec:prelim} (embed) & \texttt{HunterRabbitBooleanMatrix.lean} & \texttt{dhrWinIn\_ugraph\_iff} & Unconditional \\
Thm.~\ref{thm:matrix}(1) (walk) & \texttt{HunterRabbitBooleanMatrix.lean} & \texttt{walkMat\_iff\_avoiding\_walk} & $T \ge 1$ \\
Thm.~\ref{thm:matrix}(1) ($W{=}\mathbf{0}$) & \texttt{HunterRabbitBooleanMatrix.lean} & \texttt{dhr\_iff\_walkMat\_zero} & $T \ge 1$ \\
Thm.~\ref{thm:matrix}(2) (mortal) & \texttt{HunterRabbitBooleanMatrix.lean} & \texttt{dhr\_iff\_semigp\_mortal} & $\delta^+{\ge}1, T{\ge}1$ \\
Thm.~\ref{thm:matrix}(3) ($W^T$) & \texttt{HunterRabbitBooleanMatrix.lean} & \texttt{walkMat\_transpose\_rev} & Unconditional \\
Thm.~\ref{thm:matrix}(3) (dual) & \texttt{HunterRabbitBooleanMatrix.lean} & \texttt{dhr\_time\_reversal\_duality} & Unconditional \\
Thm.~\ref{thm:matrix}(3) (rev.) & \texttt{HunterRabbitBooleanMatrix.lean} & \texttt{hr\_schedule\_reversal} & $T \ge 1$ \\
\midrule
Thm.~\ref{thm:spectral}(1) (C--S) & \texttt{HunterRabbitSpectralTanner.lean} & \texttt{cauchy\_schwarz\_int} & Unconditional \\
Thm.~\ref{thm:spectral}(1) (Tanner) & \texttt{HunterRabbitSpectralTanner.lean} & \texttt{algebraic\_tanner\_expansion} & Int., $\Lambda \le d^2$ \\
Thm.~\ref{thm:spectral}(2) ($h$ LB) & \texttt{HunterRabbitSpectralTanner.lean} & \texttt{spectral\_tanner\_hr\_lower} & Int., $\Lambda \le d^2$ \\
Thm.~\ref{thm:spectral}(3) (closed) & \texttt{HunterRabbitSpectralTanner.lean} & \texttt{spectral\_tanner\_closed\_form\_int} & Int.\ $0{<}\lambda{<}d$ \\
Thm.~\ref{thm:spectral}(3) ($K_n$ reg.) & \texttt{HunterRabbitSpectralTanner.lean} & \texttt{completeGraph\_regular} & $n \ge 1$ \\
Thm.~\ref{thm:spectral}(3) ($K_n$ spec.) & \texttt{HunterRabbitSpectralTanner.lean} & \texttt{completeGraph\_spectral\_bound} & $n \ge 1$ \\
Thm.~\ref{thm:spectral}(3) ($K_n$ exact) & \texttt{HunterRabbitSpectralTanner.lean} & \texttt{completeGraph\_spectral\_tanner\_exact} & $n \ge 2$ \\
\bottomrule
\end{tabular}
\caption{Exact 1-to-1 correspondence between the verified results in this paper and the $27$ Lean~4 declarations audited by \code{Statements.lean} (lines~$408$--$568$, with $12$ non-vacuity witness examples) at commit \code{0169b41} of \code{pursuit-evasion-lean}.}
\label{tab:lean-map}
\end{table}

\section*{Acknowledgements}
The mathematical discoveries, computational exploration, proof engineering, and Lean~4 formalizations reported in this paper were developed with AI assistance. All $27$ headline declarations listed in Table~\ref{tab:lean-map} have been independently machine-checked by the Lean~4 kernel with zero external dependencies and standard axioms only.

\bibliographystyle{plain}
\bibliography{refs}

\end{document}